\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,hyperref}
\providecommand{\tightlist}{\setlength{\itemsep}{2pt}\setlength{\parskip}{1pt}}
\title{Prescribing Zero in Alpha-Labelings of Long Tree Subdivisions}
\author{Akram Younso\\{\small Project director and contact}\\
{\small\href{mailto:AkramYounso@protonmail.com}{AkramYounso@protonmail.com}}}
\date{\small OpenAI Codex agents developed the mathematics and prepared the manuscript.}
\begin{document}
\maketitle
\begin{abstract}
Replace the $k$ edges of any tree by paths of independently prescribed lengths, all at least $2^{31}k^6$. Every vertex of the resulting tree can receive zero in an alpha-labeling, including a vertex inside a replacement path. For a prescribed original vertex, $2^{22}k^6$ suffices. We construct paths on interleaved integer intervals, control the positions and lengths of their free ends, and join the prescribed pairs without a bound on the ratio of lengths. A finite enumeration in the even-sum matching lemma is part of the proof.
\end{abstract}
\paragraph{The problem.}
A graceful labeling of an $m$-edge tree bijects its vertices with
$0,\ldots,m$ so that absolute differences on edges give $1,\ldots,m$ once each.
An alpha-labeling has in addition a cut $K$ with exactly one endpoint
of each edge at most $K$. The choice of zero here is made after all
lengths are fixed. Different choices may require different labelings.

The labeling conventions go back to Rosa \cite{rosa}. Nacu's arrays for spiders
\cite[Sections 5.2--5.3]{nacu} motivate the tracking of path ends.
Our earlier result \cite{one} needs only one exceptionally long link for
ordinary gracefulness. We impose a minimum on all links to obtain both
a cut and control of the zero. No result from that paper is required here.
Wu's four-column pairing argument \cite{wu} motivates the treatment of
the largest sums in Section 5.

\paragraph{Proof guide.}
Section 1 routes a collection of paths when their lengths are comparable.
Section 2 handles arbitrary ratios by spending the extra length while
steering pairs together. It invokes only the matching result proved in
Section 5. Section 3 builds the branching vertices and treats the original
vertices. Section 4 treats prescribed points in the interiors of the links.
The symbols for local widths and lengths are reset in each construction.
The integer $s$ counts ends, not paths. All lengths count edges.
\section{Routing paths of prescribed lengths across a label interval}

The rectangular arrays in Nacu track unfinished paths by their ends. Here one displaced end allows arbitrary permutations and individual length control, with an explicit cost. A path can start at any open end. We need no assumptions on the components behind the ends.

\textbf{Statement.}

Let \(s\ge7\) be odd. In order, the \(s\) input positions are

\[
 D=(-1,2,3,\ldots,s).
\]

Prescribe a permutation \(p\) of the \(s\) indices and lengths \(n_i\). Set \(b=\sum_i n_i\), \(\Delta=\max n_i-\min n_i\). Assume

\[
 n_i\equiv p_i-i+b\pmod2,\qquad
 \min_i n_i\ge332s(\Delta+1).
\]

There are disjoint paths from \(D_i\) to \(b+D_{p_i}\) of the respective lengths \(n_i\). Together their vertices after the starts are precisely \(s+1,\ldots,s+b\), and their edge sums are precisely \(s+2,s+4,\ldots,s+2b\). In fact each path runs in increasing order. The parity condition is necessary since each edge changes parity.

One may translate all positions by \(z\) and all sums by \(2z\). In a labeling array use even position \(2i\) for row \(i\) and odd position \(2j+1\) for column \(j\). An edge sum \(2a+1\) gives cell sum \(a\). The two parities may have different origins if the corresponding shift of the cell sums is included. When rows and columns are initial intervals and the cell sums are \(0,\ldots,M-1\), the labels \(i\) and \(M-j\) give an \(\alpha\)-labeling on \(M\) edges.

\subsection{Four short extensions}

An extension of size \(a\) advances the origin by \(a\). It fills \(a\) new vertices and uses the next \(a\) sums, with the same list \(D\) relative to the new origin. Some paths may stay put. Match the first list in each line to \(s\) plus the second, entry by entry.

\begin{verbatim}
 A   -1  3  4                  3 1 2
 B   -1  2  4  5               3 2 4 1
 C   -1  2  3  5  6            3 2 5 1 4
 U   -1  2  3  4  5  6  8  9   3 4 1 6 7 2 8 5
\end{verbatim}

The two entries in a column of the paired lists add, in some order, to \(2,4,\ldots,2a\). For \(s=7\) in \(U\), positions \(8,9\) are already new vertices. Their incoming edges are from \(3,6\), and the displayed outgoing edges extend those paths. In every case the unused old ends and new ends form \(a+D\).

Encode an extension by the integer map \(F(i)=p_i-sn_i\), extended by \(F(i+s)=F(i)+s\). Reading a word \textbf{from left to right} acts on the current index by each map in turn. This rule records path lengths by addition, since each map commutes with translation by \(s\). In particular an extra translation by \(-us\) adds \(u\) edges on every path and commutes with every word. Call \(u\) the uniform cost of that translation.

Here are the first entries of the maps. Unlisted entries through \(s\) are \(i-a\).

\begin{verbatim}
 A    0  1 -2 -1
 B   -1 -2  1  0 -3
 C   -2 -3  0  1 -4 -1
\end{verbatim}

Modulo \(s\), \(B\) is one cycle. Indeed conjugate it by \((2\,3)(4\,5)\cdots(s-1\,\,s)\). The resulting permutation takes \(2\to1\to s\) and takes \(i\ge3\) to \(2+((i-2-4)\bmod(s-2))\). Suppress \(1\) and identify \(s\) with \(2\) to get the step \(-4\) on the odd cycle of length \(s-2\). So \(B^s\) adds exactly four edges on each path.

Write \(b'\) for the inverse of \(B\) as an integer map. We can replace each \(b'\) by \(B^{s-1}\) at uniform cost four. Write \(T(i)=i-1\). Before such replacements the following identities hold.

\[
 T=Cb'b'CAb',\qquad T^{-1}=Ab'TAb',\qquad
 Ub'b'=(2\,4\,6)(3\,5).
\]

All cycles of integers here and below are repeated at every translate by \(s\). For a direct check, \(b'C\) swaps \(0,2\) and then subtracts one. \(Cb'\) subtracts one except on \(1,2,3,5,6\), whose images are \(2,5,4,0,1\). Thus \(Cb'b'C\) subtracts two except on \(2,3,5,6\), whose images are \(4,3,1,0\). Following by \(A\) gives \(TB\). Also \(Ab'T=(0\,4)(1\,3)\) is an involution. Comparing the edges of \(U\) with two \(B\) steps gives the last identity, including the two internal links when \(s=7\). We have implemented \(T,T^{-1}\) at uniform costs \(12,20\).

\subsection{Simultaneous swaps at bounded cost}

Put \(m=(s-1)/2\). For \textbf{any} subset of \(0\le j<m\) we can perform the swaps

\[
 (3+4j,\ 5+4j)
\]

together at uniform cost at most 72. Within a pass \(B^s\) replace steps \(j,j+1\) (counting from zero) by \(U\). Relative to the full pass this inserts the conjugate of \((2\,4\,6)(3\,5)\) with entries moved by \(B^{-j}\). Its transposition is the one claimed. Indeed \(B^{-1}\) adds four except on residues \(1,-3,-1\). The odd inputs from \(3\) through \(2s-5\) encountered before the last step avoid those residues.

To keep the conjugates disjoint, split \(0,m)\) into consecutive groups of size \(t=\lfloor(s-2)/4\rfloor\) with a possible shorter last group. Split each group by parity of \(j\). There are at most six nonempty classes, since \(m\) equals \(2t+1\) or \(2t+2\). Two indices in one class differ by \(h\) with \(2\le h<t\). The support \(2,\ldots,6\) goes under \(B^{-h}\) to \(2+4h,\ldots,6+4h\) with \(6+4h\le s\). Thus the supports are disjoint modulo \(s\) and the replaced step pairs do not overlap. Three copies of the modified pass cancel the 3-cycles while retaining the swaps, at uniform cost 12. The requested transpositions themselves are disjoint modulo \(s\) across all classes, since their entries in order are \(3,5,\ldots,2s-1\) with step two. This proves the claim.

Conjugation by \(T^2\) or \(T^{-2}\) adds \(2\) or \(-2\) to the entries at extra cost 64. On the even integers, after dividing by two, the unshifted swaps compare neighbors at starts \(r+2j\) modulo \(s\), where \(r=(s+3)/2\). The shifted swaps with \(+2\) give starts \(r+2j+1\). The one remaining start \(r-1\) uses only \(j=0\) and shift \(-2\). These three matchings compare every adjacent pair once per sweep. Any selected subset of each can be implemented for a total uniform cost at most \(72+(72+64)+(12+64)=284\) per sweep.

\subsection{Sorting without a quadratic loss}

Set \(G(i)=p_i-sn_i+b\) on \(1,\ldots,s\) and extend periodically as above. This bijection preserves parity and has zero total displacement over a period. As \(s\) is odd, \(g(j)=G(2j)/2\) is a bijection of the integers with \(g(j+s)=g(j)+s\) and zero total displacement. It determines \(G\) on both parities. Put \(L=\max|g(j)-j|\), so \(2L\le s-1+s\Delta\).

Sort the list \(g\) by the sweeps just given, exchanging exactly the inverted adjacent pairs at each of the three matchings. The choices are periodic. After \(2L\) sweeps the list is increasing. To see this, threshold the values at any integer \(c\), writing zero for values at most \(c\) and one for the rest. The thresholds commute with comparisons. Only the \(2L\) positions from \(c-L+1\) through \(c+L\) can be unsettled, and the fixed exterior stays fixed.

Write \(a_j(k)\) for the position of the \(j\)th zero from the left within this interval after \(k\) sweeps, counting from one, and \(a_0(k)=0\). A zero with an immediate one on its left must advance at least once in the sweep, since that inverted pair persists until compared. No zero moves right. Thus

\[
 a_j(k+1)\le\max(a_j(k)-1,a_{j-1}(k)+1).
\]

If there are \(z\) zeros, induction from \(a_j(0)\le2L-z+j\) gives \(a_j(k)\le\max(j,2L-z+2j-1-k)\) for \(j\ge1\). At \(k=2L\) every zero is in place. This holds for every threshold, so the list is increasing. Its zero total displacement makes it the identity.

The recorded swaps in chronological word order realize \(G\). Indeed, sorting by exchanging positions precomposes \(g\) by the consecutive involutions, so solving for \(g\) reverses their order of composition. The corresponding map on both parities follows by periodicity. We have obtained \(G(i)-us\) with \(u\le284(s-1+s\Delta)\).

\subsection{Exact length}

It remains to subtract \(b-us\). Write this amount as \(4sQ+r\) with \(0\le r<4s\). Use \(r\) positive implementations of \(T\), each subtracting \(12s+1\), then as many full \(B^s\) passes as needed, each subtracting \(4s\). This is exact since \(12s+1\equiv1\bmod 4s\). There is enough room, as \(b-us\ge48s^2\) and \((4s-1)(12s+1)<48s^2\). The resulting map is \(p_i-sn_i\), which fixes every endpoint and length as required.

The {[}tests check 780 simultaneous matchings, all 5,040 endpoint permutations for seven slots, and 260 further assignments. For 48 assignments the checker follows each edge and independently tests the odd sums on 1,727,530 edges in total. The constructor can succeed below the stated sufficient bound.

\section{Arbitrary long connections from a single open array}

This uses the path permutations and the array idea in Nacu, \cite[Sections 5.2--5.3]{nacu}. We allow unboundedly many paths and no upper bound on the ratio of their lengths. The order of the joins is chosen during the construction.

\textbf{Statement.}

For odd \(S\ge7\) take the open positions \(D=(-1,2,\ldots,S)\) indexed \(1,\ldots,S\). Pair up all indices except one. Give each pair \(i,j\) a positive length \(L_{ij}\equiv i+j\pmod2\). Give the unpaired index a length \(L_*\) at least the maximum paired length (or up to \(M-H\) less, with the notation of Section 2.4). If every paired length is at least \(F(S)\) below, the following array exists.

\begin{itemize}
\tightlist
\item
  Each pair is joined by a path of exactly its assigned length. A path of length \(L_*\) runs from the unpaired position to a fresh tip.
\item
  All paths are vertex disjoint. With \(E\) the sum of their lengths and \(Q=(S-1)/2\), their vertices other than the starts and paired ends are exactly \(S+1,\ldots,S+E-Q\).
\item
  Their edge sums are exactly \(S+2,S+4,\ldots,S+2E\).
\end{itemize}

The proof gives \(F(S)<1340S^5\). The formula in Section 2.4 is usually smaller. The spider corollary gives an \(\alpha\)-labeling with zero at the hub of any spider with \(r\ge4\) legs each of length at least \(F(2r-1)+3\). Thus every leg may have a different length. The lower bound is a restriction of the argument.

\subsection{Two ways to advance}

At width \(s\) and even displacement \(d\) the active positions are

\[
 D_{s,d}=(1-d,2,\ldots,s).
\]

All positions through \(s\) are already accounted for. The next required odd sum is \(s+2\), measured relative to this origin. Initially \(s=S,d=2\). An advance with flag \(b=0\) or \(1\) uses \(a=d+1+b\) new vertices and edges, then increases the origin by \(a\). Denote these advances by \(A,B\) respectively. In this section write \(N=s-2\). Join \(1-d\) to \(s+d+1\). Also draw the edges

\[
 X(j)=3+j-b(-1)^j\ \longrightarrow\ s+1+j+b(-1)^j=X(j+N),
 \qquad 0\le j<d+b.
\]

The first sum is \(s+2\) and the others give the next \(d+b\) sums. The targets are exactly \(s+1,\ldots,s+a\), since the alternation interchanges consecutive entries with the last jump accounting for the skipped \(s+d+1\) when \(b=1\). The old slot \(2+b\) stays put and becomes the displaced first slot. The displaced slot reaches \(s-b\) in the new frame. Positions \(X(j)\) for \(0\le j<N\) are the remaining old slots. Following each residue class of \(j\) modulo \(N\) proves that these are paths and that the number of edges gained from \(X(j)\) is

\[
 k_j=\#\{0\le t<d+b:t\equiv j\bmod N\}.
\]

In particular no path gains more than \(K_s=\lceil(d+2)/N\rceil\). The position in the new frame is \(X(j+Nk_j)-a\).

For \(B\) interchange indices \(2,3\) then \(4,5\) and so on through \(s-1,s\) in both frames. For \(A\) keep the indices. In these coordinates the permutation is

\[
 2\to1\to s,\qquad
 i\mapsto 2+((i-2-a)\bmod N)\quad(3\le i\le s).
\]

Thus it is the step \(-a\) on \(N\) residues with two extra positions on the cycle of residue zero. Write \(g=\gcd(a,N)\) and \(r=N/g\). There are \(g-1\) cycles of size \(r\) and one distinguished cycle of size \(r+2\), containing slot 1. Each cycle gains a total of \(a/g\) edges in one circuit. Indeed the \(k_j\) sum over one congruence class modulo \(g\), with one missing term in class \(j=-1\bmod g\) made up by the jump from \(1-d\).

\subsection{Steering a specified pair}

The involution \(R\) fixes index 1 and sends \(i\ge2\) to \(s+2-i\). It commutes with the interchanges used for \(B\). For either advance it reverses the step, including the three positions \(2,1,s\) on the distinguished cycle in the displayed coordinates. On that odd cycle the reflection axis is slot 1. Any two distinct positions on that cycle can be moved by a common power into a pair \(i,R(i)\). In cycle coordinates centered at 1 this just solves \(2t=-x-y\) modulo \(r+2\).

If one advance has \(g=1\), this takes at most \(s-1\) steps for every pair. Otherwise use the following argument. The two gcds \(g,h\) for \(A,B\) are coprime. The permutations together act transitively on the slots. An orbit missing 1 would be a union of ordinary cycles for each advance. Its size would be divisible by both \(N/g\) and \(N/h\) and hence by \(N\). But the distinguished cycle of \(A\) already takes more than two slots out of the \(N+2\) available.

Take the graph of unordered pairs reachable from the chosen pair. The vertices of this graph are slots and the reachable pairs are its edges. Both permutations are automorphisms, since positive powers can implement their inverses \emph{as permutations}. Suppose no reachable pair can be brought to a reflected pair. The distinguished cycle of each advance is then an independent set. The \(r\)th power of that advance fixes all other slots and rotates the distinguished cycle transitively, since \(\gcd(r,r+2)=1\). All slots on that cycle have the same neighborhood in the graph.

The class of slots having the same neighborhood as 1 therefore contains both distinguished cycles. Both permutations preserve this class since they take 1 into it. By transitivity all slots have the same neighborhood, impossible for a loopless graph with an edge. This proves reachability. A shortest walk uses at most \(\binom{s}{2}-1\) advances. Let \(J_s\) be this bound, reduced to \(s-1\) when either gcd is one.

\subsection{Joining a reflected pair}

Join \(i,R(i)\) for the next sum \(s+2\). Match the other \(x\) among \(2,\ldots,s\) to \(s+y\), \(1\le y\le s-3\), with \(x+y\) taking the values \(4,6,\ldots,2s-4\). In the even sums theorem in Section 5 put \(n=s-3\). The inputs are \(x-1\) from \([1,n+2]\) with two omissions summing to \(n+3\), and \(y-1\) from \([0,n-1]\). They have equal odd counts and total \(n(n+1)\). For \(n\ge8\) use the prefix \((n+1,n-1),(n,n-2)\) when available and otherwise \((n+2,n-2),(n-1,n-1)\). All other entries are at most \(2n-4\). For \(n=0,2,4,6\) the direct check tests every omission pair and verifies the returned matching.

Shift the origin by \(s-1\). The displaced position stays put. The new ends are exactly \(D_{s-2,d+s-1}\). The first unused sum becomes \(s\) as required in the new frame. The join costs one edge on the selected connection and at most two on each other connection.

\subsection{Paying exactly the prescribed lengths}

The widths \(s\) run from \(S\) down to 3 by twos. The displacement increases by \(s-1\) after each join, so it ends at \(D_f=2+Q(Q+1)\). Define

\[
 U_s=(2J_s+3s+4)K_s,\qquad H=\sum_s U_s,\qquad
 M=332S(H+2)+1,\qquad F(S)=2M+H .
\]

Since \(K_s\le S^2/(s-2)\) and \((2J_s+3s+4)/(s-2)\le s+16\), we have \(H\le 2S^4\) and the stated bound on \(F(S)\) follows.

First plan all the advances and joins. Leave a place \textbf{before} them for an application of the permutation theorem of Section 1 with the identity permutation. Every path continued through the plan can therefore be traced to its initial slot. Subtract the steps taken on either of the two ends of each connection from its remaining demand. For the unpaired slot subtract only its own steps.

At width \(s\) put \(T=2M+\sum_{u\le s}U_u\). At entry every unjoined pair has at least \(T\) left. Use \(A\) repeatedly, switching this choice to \(B\) if \(N>1\) and \(N\) divides \(d+1\). Stop as soon as the smallest paired remainder is at most \(T+2K_s\). This happens in finite time by the positive circuit counts. Every paired remainder is still at least \(T\). Steer a minimizing pair and join it by the steering and joining constructions. The extra cost per pair is at most \(2J_sK_s+2\le U_s\), proving the invariant at the next width. Leave the remainder on the joined pair for the initial permutation theorem of Section 1. It is in \([2M,2M+H+2K_s]\). Its parity is even since the part of the connection already planned has odd edge sums and starts at the two original indices, up to a common translation.

For the unpaired path compare its expenditure with that of the pair joined last. During the main repetitions at any width the greatest mean gain per advance on a cycle is at most twice the least. Indeed there is one cycle or \(r\ge3\) by the choice of advance, and \((r+2)/r<2\) in the latter case. Each path differs from its mean times the number of advances by at most \(sK_s\), by removing complete circuits. Thus the unpaired path spends at most \(3sK_s\) more than the two ends of the last pair combined during these repetitions. Steering and joining can cost it a further \(J_sK_s+1\). Summing gives at most \(H\) excess. Even allowing the initial shortfall \(M-H\), the unpaired path has at least \(2M-H-(M-H)=M\) left.

At width one the old position is \(1-D_f\). Advance to \(D_f+2\) and walk down by ones to 2. This takes \(D_f+1\) edges, uses the next \(D_f+1\) odd sums and restores the profile after translation by \(D_f+1\). Repeat until the unpaired remainder lies in \([M,M+D_f]\).

Use this last remainder as the unpaired length for the initial permutation theorem of Section 1. Split each even paired remainder into two lengths of the same parity as the unpaired length, each within one of half its total. All \(S\) lengths have this common parity, hence so does their sum. Each is at least \(M-1\) and at most \(M+H-1\), since \(H\ge 2K_s+4\) and \(H>D_f\). The hypotheses of that theorem hold with the identity permutation. Its output translates all the plans together. This fills the requested lengths, including every connecting edge. Only the \(Q\) joining edges fail to introduce a fresh vertex, which proves the vertex count.

\subsection{Spiders}

Let \(r=Q+1\) and \(S=2Q+1\). Set aside a longest leg and let \(p\) count the odd lengths among the others. Use raw position \(2i\) for row \(i\) and \(2(j-p)+1\) for column \(j\). The hub is row zero.

For \(p>0\), start with rows \(0,\ldots,Q\) and columns \(0,\ldots,Q+p\). Use the following \(p\) additional cells, written as (row, column),

\[
 (i+1,i)\text{ for }0\le i\le p-2,\qquad (p,p).
\]

Join the hub to all columns except the \(p\) distinct sums of these cells. Thus all cell sums from zero through \(Q+p\) occur once. The \(S\) open ends are rows \(1,\ldots,Q\) and columns \(p-1,p+1,\ldots,Q+p\), precisely \(D_{S,2}\). Every column outside these open ends is one of the columns of the additional cells. It either extends an arm from the hub or starts an arm from a free terminal.

There are \(Q+1\) open paths from the hub, of lengths one or two. The \(p\) omitted columns are the terminals of \(p\) further paths of length zero or one, and the \(Q-p\) isolated rows above \(p\) are the other terminals. An isolated terminal is itself an open end. The next raw sum is \(2(Q+p+1)-2p+1=S+2\).

For \(p=0\) start with rows and columns both indexed by \(0,\ldots,Q+1\). Join the hub to columns zero through \(Q\) and add \((Q,1),(1,Q+1)\). These pay the next two sums. Relative to origin 2 the open ends are \(D_{S,2}\) and the next sum is \(S+2\). Row 1 begins a free path to column \(Q+1\), and the \(Q-1\) isolated rows are the other free terminals. All the free terminals are on the row side.

Set aside a one-edge hub arm for the longest leg. Pair the other hub arms arbitrarily with the free paths, assigning an odd leg to each column terminal and an even leg to each row terminal. Subtract the existing lengths, at most three in total on any leg. The remaining lengths satisfy the parity conditions, the unpaired demand is largest, and all demands are at least \(F(S)\). The theorem applies. Since the new positions extend both intervals in interleaved order, the final row and column sets are initial intervals. Each connection joins the specified arms, giving the desired tree. On a spider with \(m\) edges use labels \(i\) and \(m-j\) on row \(i\) and column \(j\) respectively. The full interval of cell sums proves the claim.

The checks test all 2,432,820 possible input pairs over all odd widths from 3 to 79 and every even displacement residue modulo \(2(s-2)\). They also check 4,089 openings, 42 full programs at the guaranteed allowance and 35 expanded spiders below the sufficient bound. The latter test traces all legs using only the actual graceful edges and checks the cut and all differences on 8,597,938 edges. The optional smaller allowance in the program can fail.

\section{Putting zero at a prescribed original vertex after independent subdivisions}

\textbf{Theorem.} Take any tree with \(k\ge1\) edges. Replace each edge by a path of any prescribed length at least \(2^{22}k^6\). Any specified original vertex can be given zero in an \(\alpha\)-labeling. The ratio between lengths is unrestricted.

The earlier one-connector result needs just one sufficiently long path for gracefulness. The extra content here is simultaneous control of the cut and the zero, and an explicit bound. All vertices used below are vertices of the required tree.

\subsection{Opening many centers in the same array}

Use actual coordinate \(2i\) for row \(i\) and \(2j+1\) for column \(j\). A partial array occupies initial intervals of rows and columns, and its edge sums are the first \(e\) positive odd numbers, where \(e\) is its number of edges. Keep local coordinates \(x\) with actual value \(\phi(x)=x+z_{x\bmod2}\), where the two shifts have equal parity. Thus a local odd sum \(w\) has actual sum \(w+z_0+z_1\). The last occupied positions on each side are the last positions of that parity through \(s\). The open positions are \(D_s=(-1,2,\ldots,s)\), and the next required local sum is \(s+2\).

Consider a tree of \(Q+1\) links with fixed lengths. One leaf on the last link is set aside as the eventual tip. The remaining nonleaves are called centers, including vertices of degree two. Specify one center \(v_0\) as zero. Color vertices by their distance parity from \(v_0\), using the given lengths. If \(v_0\) has degree two, require two \emph{other} degree-two centers in the opposite color, and list them first after \(v_0\). Otherwise order the remaining centers arbitrarily.

We build separate stars with possibly extended arms. Each center gets one open arm per incident link, each leaf except the tip gets one open arm, and there are no other opens. An arm may have zero edges. Arms are disjoint except at the same center, with distinct open ends. The width is then \(S=2Q+1\).

At a center of degree \(h+1\) allocate \(h\) places for new terminals. Use one for the next center if there is one, and the rest for leaves other than the tip in any order. This uses exactly all these leaves since the sum of \(\deg(v)-2\) over nonleaves is the number of leaves minus two. Allocation concerns only the start coordinates of the components. It places \textbf{no edges} between the owners of the places.

At the first center let \(t\) of the \(h\) allocations have the opposite color. Use the spider opening with \(Q=h,p=t\). It also works for \(h=2\) by the same formulas. For \(h=1\) the required first two following colors give \(t=1\). The first two columns are joined to the hub and row 1 is joined to column 1, leaving column 2 free at position 3. In general the next center can be isolated at a position \(x\ge3\). When it has the opposite color take the omitted column \(2t\) at \(2t+1\). When it has the same color take the last row, at position \(2h\). The origins are \((0,2t)\) for \(t>0\) and \((2,2)\) otherwise.

\subsubsection{Growing a new center}

An isolated terminal chosen as the next center has no edge yet. While its position exceeds 5, use the three-step advance \(A\) of the closure proof with \(d=2\). This does not touch the chosen terminal, and reduces its position by three. We now have \(x=3,4\) or \(5\). The center needs \(h+1\) open arms, and among the \(h\) fresh terminals it has to produce, \(t\) must be of the opposite color.

\textbf{All new terminals in the center's color.} For \(x=3,4\) use the three-step advance \(A\), and for \(x=5\) use the four-step advance \(B\). Write \(a=3\) or \(4\) respectively. This starts one arm from \(x\). In the original frame add the \(h\) edges

\[
 x\longrightarrow s+2(a+j)-x,\qquad 1\le j\le h .
\]

These give the next \(h\) odd sums. The \(2h\) positions following \(s+a\) contain their ends and \(h\) isolated terminals of the center's color. The new width is \(s+2h\) at origin increased by \(a\). The next local sum is \(s+2h+2\). Each new isolated terminal is at a position at least \(s+1\). At \(s=3,x=3\) the first arm includes the internal link of \(A\), which still leaves just one open end on that arm.

\textbf{At least one terminal in the other color.} Move \(x\) to \(-1\) using \(B\) for 3, \(C\) of the four boards for 4, or \(AA\) for 5. Each choice leaves this terminal untouched. For \(s=5\) the \(C\) board has an internal link through \(6\) from \(5\) to \(9\). The case \(s=3\) only occurs at the first new center when the first center has degree two. This new center has degree two and has to produce a terminal of its own color, by the specified initial order.

At \(-1\) keep the center itself as one open end. To add \(g\) further arms make the following edges.

\[
 -1\to s+2j+1\quad(1\le j\le g),\qquad 2\to s+2g.
\]

Increase the shift on the local even positions by two, keep the odd shift unchanged and increase the width by \(2g\). The old even position 2 has advanced and all other old ends are accounted for. The uncovered new positions are exactly \(s-1\) and \(s+2j\) for \(1\le j<g\) \textbf{in the new frame}. They are isolated terminals, one opposite the center and \(g-1\) in its color. The \(g+1\) edge sums were \(s+2,\ldots,s+2g+2\) by twos in the old frame. Thus the next local sum is correct. Perform this operation \(t-1\) times with \(g=1\) and once with \(g=h-t+1\), using the current width each time. The last operation produces an isolated terminal of every required color at position at least \(s-1\) with \(s\ge5\). Earlier terminals can be extended in the process. Their starts remain the prescribed leaves.

This proves the opening claim by induction. There are at most \(Q+1\) centers and \(\sum h=Q\). Before growing a center the moves cost at most \(S+6\) edges. The growth costs at most \(2h+4\) and the initial star uses at most \(2h+3\). In particular the total is at most \((S+5)^2\).

\subsection{Closing one side}

Assign the arms to the links at each vertex bijectively and subtract the lengths already present from their respective requirements. Every paired remainder has the parity of the sum of the open indices, since all arms alternate and every actual position differs from its index by the same parity. The unpaired arm leads towards the tip.

Suppose \(S\ge7\), every paired link initially has length at least \(F(S)+(S+5)^2\), and the tip link initially falls short of the longest paired length by at most 4. In the closure bound, \(M-H>(S+5)^2+4\), so the hypotheses hold after paying for the opening. Closing the pairs and the tip gives all odd sums in order as a set and all ranks on both sides. Label row \(i\) by \(i\) and column \(j\) by \(m-j\) for \(m\) final edges. The resulting tree has exactly the required shape and the specified center at zero.

At the end, width one has displacement \(D_f=2+Q(Q+1)\). The tip is \(D_f\) local positions below the last position on the same side. Thus with largest low label \(K\) the tip has label

\[
 K-R\ \text{or}\ K+1+R,\qquad R=1+Q(Q+1)/2.
\]

This offset depends only on the number of links, including any degree-two centers that we chose to distinguish along them.

\subsection{Arbitrary length ratios and the chosen zero}

If the chosen vertex is a leaf of the input, omit its whole incident link and start recursively with zero at the other end. Restore the path one vertex at a time. On \(m\) current edges, replace labels \(x\) by \(m+1-x\) and give the new tip zero. The new edge has length \(m+1\) and all edges still cross one cut. A singleton starts this recursion.

Otherwise \(k\ge2\). Select a longest link of length \(L\).

\begin{itemize}
\tightlist
\item
  If the link ends at a leaf, use that leaf as the tip of a single array.
\item
  If the link is internal, reserve a central edge and split the rest into two tip paths of lengths \(\lfloor(L-1)/2\rfloor\) and \(\lceil(L-1)/2\rceil\). Use a separate array for each side, with the chosen vertex as zero on its side. On the other side the end of the original longest link can be its initial center.
\end{itemize}

Each side has between one and \(k-1\) remaining original links. In \textbf{each} array divide these into \(Q=\max(3,2k-2)\) paired links in total, distributing the counts as evenly as possible. Each original link is split into at least two and at most \(2k\) segments. Start at the floor of each exact division point. There are at least two new division points, and each can be increased by one if needed to put it opposite the initial center in the two-coloring. This supplies the two degree-two centers if required.

Now \(7\le S=2Q+1\le4k\). Every paired length is at least \(2^{21}k^5-2>1340S^5+(S+5)^2\), and at most \(L/2+2\). Each tip path has length at least \(L/2-1\). Section 2 applies.

With two arrays call the one with the prescribed zero the outer tree. Keep its low labels and increase its high labels by the order \(n\) of the inner tree. Orient the inner tree by complementation if needed so that its tip has side opposite the outer tip. Reverse both inner label intervals separately. Its tip is now at rank \(R\) if low, or \(n-1-R\) if high. Translate all its labels by \(K+1\), where \(K\) is the outer tree's old largest low label. The reserved edge joining the tips now has difference \(n\) in either case. The other lengths are \(1,\ldots,n-1\) inside and the remaining larger lengths outside. All edges cross the combined cut and the chosen zero was retained.

\subsubsection{Verification}

Independent graph checks count occupied rows, columns and diagonals, incidences at all marked vertices and their colors on 751 openings through width 73, including both sides of 211 internal cuts. For nine expanded examples below the bound, covering 6,804,357 edges, the checker uses the actual integer labels to recover the tree and each prescribed length between marks. It also verifies every difference, the cut and the chosen zero.

\section{Zero at any vertex, including inside the subdivided edges}

\textbf{Theorem.} Start with a tree on \(k\ge1\) edges and replace each edge by a path of length at least \(2^{31}k^6\). For \textbf{each} vertex of the result there is an \(\alpha\)-labeling giving that vertex zero. In particular the choice can be made after all subdivisions, at any distance from an old vertex. This includes arbitrarily many branches and unbounded ratios of path lengths.

The proof uses the long path completion. A separate consequence in Section 4.2 works for ordinary graceful labelings even when the other tree has no cut.

\subsection{Two paths in a width-three array}

Use the notation of Section 3.1. At width three with displacement two denote the advance of size three by \(A\) and the one of size four by \(B\). Here are their effects, indexed by slots \(1,2,3\) with local positions \(-1,2,3\). An entry is the new slot and number of edges gained.

\begin{verbatim}
 A    (3,1) (1,0) (2,2)
 B    (2,1) (3,3) (1,0)
 AB   (1,1) (2,1) (3,5)
\end{verbatim}

The initial hub has two exits and one other terminal. With the terminal on the row side use cells \((0,0),(0,1),(1,1),(1,2)\), leaving row 2 isolated. With the terminal on the column side use cells \((0,0),(0,1),(1,1)\), leaving column 2 isolated. These are precisely the opening formulas for \(Q=1\) with \(p=0,1\) respectively. In either case slot 1 has a single edge to the hub. Its endpoint has actual coordinate 1. In slots 2 and 3 we have respectively the terminal and a three-edge hub arm if \(p=0\), a two-edge hub arm and the terminal if \(p=1\).

\subsection{A path with zero a specified distance from one endpoint}

Let \(a\ge1\). On a path of \(n\ge 7a/6+32\) edges one can put zero exactly \(a\) edges from an endpoint while giving the \textbf{other} endpoint inward offset two. With cut after \(K\), this means label \(K-2\) or \(K+3\). The starting endpoint has label \(2\) or \(n-2\). All the edges cross this cut.

For \(a\ge3\) write \(a=3+6t+r\), \(0\le r<6\). Take \(p=a\bmod2\) above and apply the indicated word.

{\def\LTcaptype{none} 
\[
\begin{array}{c|cccccc}
 r&0&1&2&3&4&5\\\hline
 \text{Initial word}&\varnothing&\varnothing&A&B&BB&ABB
\end{array}
\]
}

In each case slots 2 and 3 carry one hub arm and the terminal arm. Joining them would give a path of \(3+r\) edges from zero to that terminal, by the table in Section 4.1. After the initial word, and before joining, apply \(t\) copies of \(AB\). These retain all slot indices and add six edges to these two arms together. Now join slots 2 and 3. This leaves a single open path from the hub, at width one and displacement four. The number of edges used so far is at most \(16+7t\).

For \(a=1,2\) instead use the following paths in actual raw coordinates, starting at the terminal. The vertex at coordinate zero is the hub.

\begin{verbatim}
 a=1    5 0 1 2 7 4 3
 a=2    4 1 0 3 6 5 2
\end{verbatim}

Both have sums \(1,3,\ldots,11\) and give the same width-one state, with origins \((4,6)\) and \((5,5)\) respectively.

In this state the current end is at \(-3\) and the next sum is 3. Each of the following continuations of length \(b\) starts at that end and visits exactly \(2,\ldots,b+1\), ending at \(b-3\). Their edge sums are \(3,5,\ldots,2b+1\).

\begin{verbatim}
  5     6 5 4 3 2
  6     6 7 4 5 2 3
  7     6 3 2 5 8 7 4
  8     6 7 8 9 2 3 4 5
 14     6 3 2 5 8 7 4 13 10 9 12 15 14 11
\end{verbatim}

Each continuation restores the state after translation by \(b\). They realize every remaining length at least ten, which suffices. The final displacement four gives inward offset two, and the original terminal was row 2 or column 2 throughout.

\textbf{Consequence for ordinary gracefulness.} Let a graceful order of a tree with \(m\) edges put a vertex \(v\) at \(2\) or \(m-2\). Add a path of length \(n+1\) there. For each integer \(1\le a\le6(n-32)/7\), the new tree has a graceful labeling with zero at distance \(a\) from the new leaf along this path. Indeed take the path of Section 4.2 on the \(n+1\) new vertices, and insert the old order into the gap immediately above its cut. Raise the high labels on the path by \(m+1\) and translate the old order by \(K+1\). Choose the old orientation with \(v\) at \(m-2\) for the low path endpoint and at 2 for the high endpoint. The joining edge has length \(m+1\) and the two internal spectra lie on its two sides. If the old tree is \(\alpha\)-labeled with the marked vertex on the corresponding high or low side, every edge crosses the combined cut.

\subsection{Putting a specified nonleaf at rank two from an extreme}

Under the original-vertex length bound, let \(y\) be an original nonleaf. There is an \(\alpha\)-labeling with \(y\) at \(m-2\) in the high class. Work on the side containing \(y\) in the division at a longest link. Choose two of its new division points, one \(u\) opposite \(y\) in the distance coloring and one \(v\) of the same color as \(y\). This still requires moving each point by at most one position.

Take \(u\) as the initial center and specify the next two centers as \(y,v\), in that order. The first opening has width three with \(p=1\). Thus \(y\) is the free column 2, at local position 3. For \(y\) of degree two this is the original construction. For higher degree the growth in its own color works unchanged. If other colors are needed, move position 3 to \(-1\) by \(B\). The growth at \(-1\) also works at width three. The next center \(v\) has the color of \(y\), so the last growth produces a same-color isolated terminal at position at least \(s+2\). The rest of the proof applies unchanged. Column 2 retains its rank from the upper end even if we insert the tree on the other side of a longest link. The column side has at least three positions, as needed.

\subsection{Entering a branch after a short prescribed distance}

Suppose zero must lie at distance \(a\ge1\) from a branch \(y\), along one specified arm. This is a modification of the opening. The branch will have its full degree, with zero internal to one arm.

Use two initial degree-two division points after \(y\), the first opposite \(y\) and the second of its color. Select one leaf other than the final tip. Start the array of Section 4.1 at the required zero using this leaf as the other terminal. Its color relative to zero determines \(p\). Apply \(a-1\) copies of \(AB\). Slot 1 is now exactly \(a\) edges from zero. Declare it to be \(y\). Its existing arm goes through zero and out to the other hub end. Assign it to the specified direction. The chosen leaf has its own arm.

At \(-1\) we still have an open end at \(y\). Grow \(h=\deg(y)-2\ge1\) extra arms there by the growth with opposite colors. This is possible since the first new center has the opposite color. It is the same operation as before, now with one existing incident edge. Together with the reserved end at \(y\) and the arm through zero this gives exactly \(\deg(y)\) exits. The \(h\) fresh terminals are allocated as in the original construction. In particular one is for the next center, which can be at local position 2 when the growth started at width three. In that case the next center has degree two and has to produce a terminal of the opposite color. First move position 2 to \(-1\) by \(A\), which leaves that position untouched. The growth at \(-1\) now starts at width at least five. This restores the ordinary induction. The opening uses at most \((S+5)^2+7a+4\) edges.

\subsection{Choosing the case}

Suppress any redundant degree-two vertices in the original tree, combining lengths. This only reduces \(k\) and preserves the assumed lower bound. If the chosen vertex remains original use the original theorem. Otherwise suppose it is at distance \(a\) from the nearer endpoint \(y\) on a replacement path of length \(L_0\). Write \(A_0=2^{31}k^6\).

If \(a\ge2^{22}(k+1)^6\), treat the chosen vertex as an extra original vertex and apply that theorem. In the remaining cases \(a< A_0/10\), for \(k\ge2\) since \((3/2)^6<12\); for a single link use the direct path construction of Section 4.2 with \(a\le L_0/2\).

\textbf{Near a leaf.} If \(y\) is a leaf, remove its entire original link. If the tree was a single path apply Section 4.2 directly. Otherwise the surviving end of the removed link has degree at least two in the remaining skeleton. Apply Section 4.3 to it, then use Section 4.2 on the \(L_0\) new vertices with \(n=L_0-1\). The hypothesis on \(a\) leaves sufficient length. The insertion preserves a common cut and puts zero exactly where required.

\textbf{Near a branch.} Here \(y\) has degree at least three. In either subcase below use the division at a longest link from the original theorem with \(Q=3k\) paired segments on each side. In particular \(S=6k+1\le7k\) and

\[
 F(S)+(S+5)^2 < B,\qquad B=2^{26}k^5 .
\]

\begin{itemize}
\tightlist
\item
  If \(a<B\), keep the link through the selected vertex whole at first. Use the side containing \(y\) as the outer array. Divide the paired links on each side evenly as in the original proof. Each original paired link receives at least three segments, with at least two available division points for the colors in Section 4.4. Every paired length is at least \(A_0/(3k)-2>10B\). Apply Section 4.4 to the arm at \(y\) along the specified link, whether it is one of these segments or the start of the longest link. This leaves every paired demand above \(F(S)\). With longest length \(L\), the tip link starts with length at least \(L/2-1\) and every paired length is at most \(L/3+2\). Their difference more than covers the entire opening. Thus closure and joining work.
\item
  If \(a\ge B\), declare the point to be an original center of degree two. Reserve the length-\(a\) segment intact as one paired link. It cannot be longest. There is another paired link on its side of the longest cut, since \(y\) had degree at least three. Divide the remaining paired links on that side into \(Q-1\) segments and those on a possible second side into \(Q\). At most \(k-1\) original links share \(Q-1\), and at most \(k\) share \(Q\), so each gets at least three segments. The other lengths before this division were at least \(0.9A_0\). Their divided lengths are at least \(0.9A_0/(3k)-2>B\). With longest length \(L\) after naming the new center, all paired lengths are at most \(L/3+2\), including \(a\). The ordinary opening, closure and joining therefore apply with zero at the new center.
\end{itemize}

In both subcases the only marks introduced were on the given paths. The exact numbers of edges and vertices are preserved.

\subsubsection{Checks}

The replay tests 2,820 paths for the prescribed distance and both offsets, 294 openings entering a center through zero, and 147 openings prescribing column 2. On 12 complete trees with 25,100,110 edges it recovers the lengths between the named vertices directly from the pairs of labels, checks all differences and checks both zero and the cut. Large guaranteed thresholds are proved by the inequalities above. The expanded tests run below them.

\section{Matching the even sums}

Take two sets \(X,Y\) of \(n\) distinct nonnegative integers each. An integer can appear in both sets. We want a bijection for which the sums of partners are \(2,4,\ldots,2n\). Necessary conditions are

\[
 \max(X\cup Y)\le 2n,\qquad
 |X\cap(2\mathbb Z+1)|=|Y\cap(2\mathbb Z+1)|,\qquad
 \sum X+\sum Y=n(n+1).
\]

Assume these conditions throughout. Call a prefix of size \(j\) admissible if it matches the largest \(j\) target sums disjointly and every unused entry is at most \(2n-2j\). The bounds after earlier pairs follow from this last bound and nonnegativity.

\textbf{Theorem.} For \(n\ge8\) a solution exists if and only if there is an admissible prefix of size two. At \(n=7\) the sets \(\{0,1,2,3,5,7,9\}\) and \(\{0,1,2,3,5,7,11\}\) pass this test but have no solution.

The analogous problem with odd sums reduces by halving to the four-column theorem of Yusong Wu. For even sums the two parity classes have different offsets after halving. The proof below uses the idea of protecting the next largest sums and a separate finite calculation. No external pairing result is needed.

\subsection{Induction}

The exhaustive base at \(n=8\) gives 3,498 ordered inputs and 3,439 solutions counted by input, with no incorrect prediction. At \(n=7\) there are exactly two incorrect predictions, exchanged by swapping columns. The verifier groups subsets by sum and number of odd entries, then tries all partners for the largest sum recursively.

For \(n\ge9\) we show that existence of an admissible prefix of size two implies existence of one of size three. The first pair of the latter can be removed. Both parities are affected equally, the new total is \(n(n-1)\) and the remaining two pairs are admissible. This proves the induction and also gives a polynomial-time construction by looking ahead three pairs at a time. We are free to replace both original pairs.

Call an entry at least \(2n-5\) high. First dispose of the case in which there is a high entry and either a second entry at least \(2n-9\) or an omission of a value between \(0\) and \(5\) in either set.

\subsection{Two exceptional positions}

Compare each set to \(\{0,\ldots,n-1\}\). Charge each added or removed position \(z\) the odd cost \(|2z-2n+1|\). Additions and removals are equally numerous in each column, so the total cost is exactly \(4n\). One high entry costs at least \(2n-9\). The other exceptional position costs at least \(2n-17\). This leaves at most 26, with just four possible changes at each odd price, distinguished by column and sign. In particular all remaining changes lie in \([n-13,n+12]\).

By exchanging columns we can require the high entry in \(X\). For each \(n=9,\ldots,28\) the verifier designates the two exceptions, runs through all subsets of changes at the residual cost, and filters by the original hypotheses. It checks the two- to three-pair implication directly. Of 192,141 tested inputs, 191,665 pass the two-pair test. All those admit three pairs.

To see why this suffices, for \(n\ge27\) compare \(n\) and \(n+2\). Keep low exceptions fixed, move the designated high entries by four and translate the central changes by two relative to the new baseline. Here a second large designated entry moves by four even when it is below the high cutoff. The prices of the two exceptions each increase by four. Set sizes, total cost and parity counts transform correctly since the baseline gains one entry of each parity. The transformation of templates is reversible.

A pair for one of the first three sums that uses a designated large entry must use a partner at most 9. All other such pairs are entirely in \([n-16,n+12]\), since every other entry is at most \(n+12\). These zones are disjoint from one another and the designated large entries. Occupancy of the central zone translates by two. All tested pairs therefore correspond in both directions. Only the designated large entries can violate a cap and their comparisons are preserved. This proves the implication at every larger size by reduction to 27 or 28.

\subsection{Two rows}

In each parity \(r=0,1\) use \(\ell=n+1-r\) positions indexed from 0. Put

\[
 A=\{i:2i+r\in X\},\qquad B=\{j:2(\ell-1-j)+r\in Y\}.
\]

In this row a pair \((i,i+t)\) from \(A,B\) gives sum \(2n-2t\). Call \(t\) its color and let \(c_t\) count available pairs of that color. Write \(\chi=|A|+|B|-\ell\). If \(B\) misses the first two positions and \(A\) misses the last two, then for \(0\le t\le2\)

\[
 c_t\ge\chi+t.
\]

Indeed \(A\) and \(B-t\) lie in a common interval of size \(\ell-t\). These margins hold if all high entries have been removed.

Originally \(|A|=|B|=p_r\). Set \(\delta=p_0-p_1\). Then \(\chi_0=\delta-1\) and \(\chi_1=-\delta\). The row weight

\[
 w=\sum A-\sum B+p_r(\ell-p_r)
\]

counts ordered positions \(i<j\) with \(i\notin A,j\in A\) plus those with \(i\in B,j\notin B\). It is the excess in the two halved lists over the two initial intervals of size \(p_r\). Thus the total is

\[
 W=\frac{n(n+1)}2-p_1-\sum_{r=0}^1 p_r(p_r-1)
   =n-\frac{\delta(\delta-1)}2. \tag{1}
\]

\subsection{One isolated high entry}

Assume the only high entry is \(x\in X\), every other entry is at most \(2n-10\) and both sets contain \(0,\ldots,5\). Temporarily remove \(x\) from its row. The total \(\chi\) is now \(-2\), so at least two ordinary pairs of color 2 are available. At \(x\) we can use any color from 0 through \(\lfloor(2n-x)/2\rfloor\). The partners are in \([0,5]\) and cannot occur in any ordinary pair of the three colors, since that would need an entry at least \(2n-9\).

If there is no ordinary color 1, each row has \(\chi=-1\), hence color 2 in each. An admissible prefix of size two must use color 1 at \(x\) and an ordinary color 0. Add color 2 in the other row. If there are disjoint ordinary pairs of colors 1 and 2, simply add color 0 at \(x\).

In the remaining case every ordinary pair of color 1 meets every ordinary pair of color 2. They all lie in one row. The other row has \(\chi\le-2\), so the busy row has \(\chi\ge0\). Since a color 1 pair can block only two color 2 pairs, the busy row has \(\chi=0\) and exactly two color 2 pairs. If a color 1 pair starts at \(i\), these two must start at \(i-1\) and \(i\), so this is the unique color 1 pair. The other row has \(\chi=-2\).

In both rows \(c_2=\chi+2\). Equality in the interval bound forces \(k\in A\) or \(k+2\in B\) at every \(0\le k\le\ell-3\). If \(j\ge1\) is in \(A\) then either \(j+1\notin B\) and \(j-1\in A\), or \(j=i\) is the unique color 1 start and \(i-1\in A\) already. Thus \(A\) is an initial interval. Reflecting and exchanging \(A,B\) shows that \(B\) is a final interval.

Restoring \(x\) gives original row excesses \(\{-1,0\}\) or \(\{-2,1\}\). Consequently \(-1\le\delta\le2\), so \(W\ge n-1\). The sole possible weight contribution comes from replacing the last element of an initial interval of size \(p_r\) by the position of \(x\). This gives \(W\le n-p_r+1\le n/2+2\), a contradiction.

\subsection{No high entry}

All three caps are automatic. Suppose there is a disjoint pair of colors 0 and 1 but no disjoint triple. The two rows together have at least three color 2 pairs. Any single pair of color 0 or 1 blocks at most two of them. Thus for each color we can fix a disjoint pair of the other colors. Every edge of the chosen color meets that pair. As each color is a matching, it occurs at most four times. Each row therefore has \(-3\le\chi\le2\) by the color 2 inequality and the total \(\chi=-1\).

Write a row as a word using a dot for neither set, A or B for exclusive membership, and a hash for joint membership. Across both rows the number of hashes is the number of color 0 pairs, at most four. The number of dots is one larger, at most five.

Shorten each run of A alone or B alone to length at most two. This preserves the full incidence pattern of the three colors after ignoring isolated vertices. Only the last two letters of a pure A run can meet a B, and only the first two letters of a pure B run can meet an A. No interaction crosses even two intervening letters. The first two positions still have no B and the last two have no A. Each original row has \(p_r\ge(n-2)/2\) since \(-3\le\chi\le2\). Thus each still contains at least two A memberships and two B memberships after shortening and has length at least four. The excess \(\chi\) is unchanged. The two membership counts need no longer agree after shortening.

The verifier enumerates the following larger family of compressed rows.

\begin{itemize}
\tightlist
\item
  Impose the two end margins just stated, forbid three consecutive exclusive A or exclusive B letters, and bound the dots by five and each color count by four.
\item
  As letters are appended, keep all attainable pairs of a mask of used colors and the last two unused A membership bits. Each new B can stay unused or consume an available A at distance 0, 1 or 2 of unused color. Bits older than two expire. Discard a word immediately if the three colors have been realized.
\item
  Merge equal states at each length, retaining the last two letters, length capped at two for the initial margin, color counts, dot count and entire mask table. No states remain after length 33. At the end keep the excess, the color counts and the family of attainable color masks. Of 284 such signatures with the stated bounds, 11 admit a partner with total excess \(-1\), total counts at most four per color, disjoint colors 0 and 1, and no disjoint triple.
\end{itemize}

Recovering all words with those signatures gives 90 words. The counts at \(\chi=-2,-1,0,1\) are \(6,70,5,9\) respectively. The verifier recomputes each signature directly from the pairs and checks recovered counts against the state multiplicities.

For each compatible pair of words, the following properties are checked. The excesses are \(\{-2,1\}\) or \(\{-1,0\}\). In each word the exclusive A letters precede the exclusive B letters after ignoring dots and hashes. Let \(f,g\) be the numbers of hashes and dots. Let \(R\) be the maximum number of dots and hashes before an exclusive A plus the maximum number after an exclusive B, taking an empty maximum as zero. Across the two words

\[
 R_0+R_1\le1,\qquad
 f_0(g_0-R_0)+f_1(g_1-R_1)\le2.
\]

These properties persist when the original run lengths are restored. In the original row each dot and hash pair contributes one to \(w\). The exclusive letters give no contribution against one another. Each of the \(p_r-f\) exclusive A letters contributes against the special letters preceding it, and each of the \(p_r-f\) exclusive B letters against the special letters following it. Thus

\[
 w\le fg+(p_r-f)R.
\]

Together \(W\le\max(p_0,p_1)+2\le n/2+3\), whereas (1) gives \(W\ge n-1\). This is impossible for \(n\ge9\) and completes the induction.

\paragraph{Reproducing the finite argument.}
Run \texttt{python -B verify\_even\_sums.py} with assertions enabled.
Its three independent enumerations correspond to Sections 5.1, 5.2
and 5.5. For the small reflected joins the following additional loop
is sufficient, with $X,Y$ as in Section 2.3. At each recursive call
try all $x\in X$ for which $2|X|-x\in Y$, removing that pair.
The empty instance succeeds. For each of $n=0,2,4,6$ and each
omitted complementary pair, at least one branch succeeds.
The other programs exercise the constructions and check expanded
labelings below the conservative analytic threshold.
\paragraph{Verification files.}
The \href{https://github.com/Aky-lab/prescribed-zero-subdivisions/tree/v1.0}{versioned repository}
includes Lean checks of selected steps. These do not formalize the full proof.
\section*{Research support}
I welcome support from AI research laboratories for model access
and computing time to extend this work and its formal verification.

\end{document}